\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sign patterns with one negative entry outside the diagonal and eventual exponential positivity}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\QQ}{\mathcal Q}
\newcommand{\MM}{\mathcal M}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\file}[1]{\texttt{#1}}

\title[One negative entry and eventual exponential positivity]{Sign patterns with one negative entry outside the diagonal and eventual exponential positivity}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A real square matrix $A$ is eventually exponentially positive if all entries of $e^{\tau A}$ are positive for all large $\tau$. A sign
pattern requires this property if every real matrix with these signs has it. Irreducible patterns without negative entries outside the
diagonal require it. The theorem of Ellison, Hogben and Tsatsomeros (2010) that there are no others needs an additional assumption. We
characterize, for every order, the patterns with exactly one negative entry outside the diagonal that require eventual exponential
positivity. There are four conditions on the digraph of the positive entries and the signs on the diagonal. The last one concerns nested
paths through vertices with negative diagonal entries, and it matters only from order six on. The proof reduces the question to the sign of
the imaginary part of an entry of $(N+iI)^{-1}$, where $N$ is an $M$-matrix with a given digraph. For patterns with several negative
entries we give a complete answer if the pairs of opposite signs lie far enough apart, and the complete lists of orders four and five.
\end{abstract}

\maketitle

\section{Introduction}

A real square matrix $A$ is \emph{eventually exponentially positive} (EEP) if there is a $\tau_0$ such that all entries of $e^{\tau A}$ are positive
for all $\tau\ge\tau_0$. It is \emph{eventually exponentially nonnegative} (EEN) if all entries are nonnegative for all $\tau\ge\tau_0$. A \emph{sign
pattern} is a square array $S=(S_{ij})$ of signs $+$, $-$ and $0$, and $\QQ(S)$ is the set of all real matrices $A=(a_{ij})$ such that every $a_{ij}$
has the sign $S_{ij}$. The pattern $S$ \emph{requires} a property if every matrix in $\QQ(S)$ has it.

If $S$ is irreducible and has no negative entry outside the diagonal, then $S$ requires EEP. Theorem 2.9 of Ellison, Hogben and Tsatsomeros \cite{EHT}
says that there are no other sign patterns of order at least $2$ with this property. In the companion paper \cite{I} we showed that this is true for
patterns without \emph{mixed pairs}, which are pairs of indices $s\ne t$ such that one of the entries $S_{st}$ and $S_{ts}$ is positive and the other
one is negative, and false in general. The smallest example has the rows $(0,+,-)$, $(0,0,+)$ and $(+,0,0)$. The necessary conditions in \cite{I},
which extend conditions of Erickson \cite{E}, are not sufficient, and \cite[Section 8]{I} asks which patterns with mixed pairs require EEP. Here we
answer this for patterns with exactly one negative entry outside the diagonal. Sections \ref{sec:separated} and \ref{sec:small} have results for
several negative entries. Related work on a weaker property, algebraic positivity, is discussed in \cite[Section 1.4]{I}.

\subsection{The main theorem}

Let $S$ be a sign pattern of order $n\ge2$ with exactly one negative entry outside the diagonal, $S_{st}=-$ with $s\ne t$. Let $D$ be the digraph with
the vertices $1,\dots,n$ and an arc $(j,k)$ for every positive entry $S_{jk}$ with $j\ne k$. So neither the negative entry nor the diagonal entries
belong to $D$. A vertex $j$ is \emph{bound} if $S_{jj}=-$, and \emph{free} if $S_{jj}$ is $0$ or $+$. The vertices other than $s$ and $t$ are the
\emph{inner} vertices. All vertices of a path are different, and a single vertex is a path, too.

A \emph{descent} is a sequence $P_1,\dots,P_m$, $m\ge1$, of pairwise disjoint paths of $D$ whose vertices are bound inner vertices, such that
\begin{enumerate}
\item[(1)] $D$ has an arc from $s$ to the first vertex of $P_1$ and an arc from the last vertex of $P_1$ to $t$, and
\item[(2)] for $2\le l\le m$, $D$ has an arc from a vertex of $P_{l-1}$ to the first vertex of $P_l$ and an arc from the last vertex of $P_l$ to a
vertex of $P_{l-1}$.
\end{enumerate}

\begin{theorem}\label{thm:main}
Let $S$ have exactly one negative entry outside the diagonal, $S_{st}=-$. Then $S$ requires eventual exponential positivity if and only if the
following conditions hold.
\begin{enumerate}
\item[(A)] $D$ is strongly connected, $(t,s)$ is an arc of $D$, and it is the only arc that leaves $t$ and the only arc that enters $s$.
\item[(B)] $S_{ss}$ and $S_{tt}$ are not positive.
\item[(C)] Some inner vertex is free.
\item[(D)] In every descent all paths have at most two vertices.
\end{enumerate}
If $S$ is irreducible and one of them fails, then $S$ does not even require eventual exponential nonnegativity.
\end{theorem}

The conditions (A), (B) and (C) follow from the necessary conditions in \cite{I}. New are (D) and the sufficiency. A path with three vertices in a
descent needs three bound inner vertices, so by (C) the condition (D) can fail only for $n\ge6$. For $n\le5$ the patterns are given by (A), (B) and
(C), and there are $48$, $6912$ and $3340480$ of them for $n=3$, $4$ and $5$. If every path of $D$ from $s$ to $t$ has a free inner vertex, then there
are no descents. This is the family of \cite[Theorem 4.1]{I}.

For example, a path from $s$ to $t$ whose inner vertices are all bound has at most two inner vertices by (D). If it has only one, $a$, then a cycle of
bound vertices through $a$ has length at most $3$.

\subsection{Examples}\label{sec:examples}

Figure \ref{fig:one} shows the digraph $D$ for five patterns. The first one satisfies all conditions, so it requires EEP. Its only descent consists of
the path with the vertex $1$. Each of the others violates exactly one condition.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.8,f/.style={circle,draw,inner sep=1.5pt},b/.style={circle,draw,fill,inner sep=1.5pt}]
\node[f,label=left:{$s$}] (s) at (0,0) {};
\node[f,label=right:{$t$}] (t) at (2,0) {};
\node[b,label=above:{$1$}] (a) at (1,1) {};
\node[f,label=below:{$2$}] (c) at (1,-1) {};
\draw[->] (s) to (a);
\draw[->] (a) to (t);
\draw[->] (s) to (c);
\draw[->] (c) to (t);
\draw[->] (t) to[bend left=14] (s);
\draw[->,dashed] (s) to[bend left=14] (t);
\node[font=\small] at (1,-2.1) {(a) requires EEP};
\begin{scope}[xshift=3.7cm]
\node[f,label=left:{$s$}] (s) at (0,0) {};
\node[f,label=right:{$t$}] (t) at (2,0) {};
\node[f,label=above:{$1$}] (a) at (1,1) {};
\draw[->] (s) to (a);
\draw[->] (a) to[bend left=14] (t);
\draw[->] (t) to[bend left=14] (a);
\draw[->] (t) to[bend left=14] (s);
\draw[->,dashed] (s) to[bend left=14] (t);
\node[font=\small] at (1,-2.1) {(b) violates (A)};
\end{scope}
\begin{scope}[xshift=7.4cm]
\node[f,label=left:{$s$}] (s) at (0,0) {};
\node[f,label=right:{$t$},label=below:{$+$}] (t) at (2,0) {};
\node[f,label=above:{$1$}] (a) at (1,1) {};
\draw[->] (s) to (a);
\draw[->] (a) to (t);
\draw[->] (t) to[bend left=14] (s);
\draw[->,dashed] (s) to[bend left=14] (t);
\node[font=\small] at (1,-2.1) {(c) violates (B)};
\end{scope}
\begin{scope}[xshift=11.1cm]
\node[f,label=left:{$s$}] (s) at (0,0) {};
\node[f,label=right:{$t$}] (t) at (2,0) {};
\node[b,label=above:{$1$}] (a) at (1,1) {};
\draw[->] (s) to (a);
\draw[->] (a) to (t);
\draw[->] (t) to[bend left=14] (s);
\draw[->,dashed] (s) to[bend left=14] (t);
\node[font=\small] at (1,-2.1) {(d) violates (C)};
\end{scope}
\begin{scope}[xshift=14.8cm]
\node[f,label=left:{$s$}] (s) at (0,0) {};
\node[f,label=right:{$t$}] (t) at (3,0) {};
\node[b,label=above:{$1$}] (a) at (0.6,0.9) {};
\node[b,label=above:{$2$}] (b) at (1.5,1.1) {};
\node[b,label=above:{$3$}] (c) at (2.4,0.9) {};
\node[f,label=below:{$4$}] (e) at (1.5,-1) {};
\draw[->] (s) to (a);
\draw[->] (a) to (b);
\draw[->] (b) to (c);
\draw[->] (c) to (t);
\draw[->] (s) to (e);
\draw[->] (e) to (t);
\draw[->] (t) to[bend left=10] (s);
\draw[->,dashed] (s) to[bend left=10] (t);
\node[font=\small] at (1.5,-2.1) {(e) violates (D)};
\end{scope}
\end{tikzpicture}
\caption{The digraph $D$ (solid arcs) and the negative entry (dashed). Filled vertices are bound, open vertices are free. The diagonal entry of
a free vertex is $0$, except for the vertex $t$ in (c), where it is positive.}\label{fig:one}
\end{figure}

With the vertices in the order $s,1,\dots,t$ the matrices
\[
  \begin{pmatrix}0&1&-10\\0&0&10\\1&10&0\end{pmatrix},\quad
  \begin{pmatrix}0&1&-10\\0&0&1\\1&0&10\end{pmatrix},\quad
  \begin{pmatrix}0&1&-4\\0&-1&1\\1&0&0\end{pmatrix},\quad
  \begin{pmatrix}0&7&0&0&1&-80\\0&-4&7&0&0&0\\0&0&-4&7&0&0\\0&0&0&-4&0&7\\0&0&0&0&0&1\\1&0&0&0&0&0\end{pmatrix}
\]
have the patterns (b), (c), (d) and (e), and they are not EEP. For the first two the rightmost eigenvalue $h$ is real ($9.54\dots$ and $8.88\dots$),
but its right eigenvector $x$ has entries of different signs: for (c) the last row gives $x_s=(h-10)x_t$. For the other two the rightmost eigenvalues
are not real: (d) has the eigenvalues $-0.10\dots\pm1.95\dots i$ and $-0.78\dots$, and (e) has the eigenvalues $0.035\dots\pm9.07\dots i$ and only one
positive eigenvalue, $0.023\dots$.

\section{Tools and the first three conditions}\label{sec:tools}

\begin{lemma}\label{lem:pf}
Let $A$ be a real matrix of order $n\ge2$.
\begin{enumerate}
\item[(a)] $A$ is EEP if and only if it has a simple real eigenvalue $h$ with positive right and left eigenvectors, and all other eigenvalues have
real part less than $h$.
\item[(b)] If $A$ has a nonreal eigenvalue whose real part is larger than every real eigenvalue of $A$, then $A$ is not EEN.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is known \cite[Proposition 1.6]{ACE}. (b) Let $\varrho$ be the largest real part of an eigenvalue of $A$. If $e^{\tau A}\ge0$ for all large
$\tau$, then by the theorem of Perron and Frobenius $e^{\tau\varrho}$ is an eigenvalue of $e^{\tau A}$ for all large $\tau$. So
$\tau\omega\in2\pi\mathbb Z$ for some eigenvalue $\varrho+i\omega$ of $A$, where $\omega\ne0$ by assumption. For each of the finitely many $\omega$
this holds only for a discrete set of numbers $\tau$, a contradiction.
\end{proof}

We say that a real matrix $A_0$ \emph{fits} a sign pattern $S$ if every nonzero entry of $A_0$ has the sign that $S$ has at this place.

\begin{lemma}\label{lem:fit}
If a matrix $A_0$ that fits $S$ has a nonreal eigenvalue whose real part is larger than every real eigenvalue of $A_0$, then $S$ does not require EEN.
\end{lemma}

\begin{proof}
We replace the zeros of $A_0$ at the places of nonzero entries of $S$ by small numbers with the right signs. If they are small enough, the new matrix
$A\in\QQ(S)$ has a nonreal eigenvalue near the given one, and every real eigenvalue of $A$ is near a real eigenvalue of $A_0$. So Lemma
\ref{lem:pf}(b) applies to $A$.
\end{proof}

The next lemma holds for any number of negative entries. The digraph $D$ and free vertices are defined as in the introduction.

\begin{lemma}\label{lem:abc}
Let $S$ be an irreducible sign pattern of order at least $2$ that requires EEN, and let $S_{st}=-$ with $s\ne t$.
\begin{enumerate}
\item[(a)] $D$ is strongly connected, $(t,s)$ is an arc of $D$, and it is the only arc that leaves $t$ and the only arc that enters $s$.
\item[(b)] $S_{ss}$ and $S_{tt}$ are not positive, and some vertex other than $s$ and $t$ is free.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Gamma$ be the digraph of all nonzero entries of $S$ outside the diagonal. It is strongly connected. By \cite[Lemma 5.1]{I} the following holds.
(i) Every cycle of $\Gamma$ consists of positive arcs or is a mixed pair. (ii) If $S_{st}=-$ and $S_{ts}=+$, then there is a path of positive arcs
from $s$ to $t$, the arc $(t,s)$ is the only path from $t$ to $s$ in $\Gamma$, and some vertex other than $s$ and $t$ is free. (iii) If $S_{st}=-$
with $s\ne t$, and $Z$ is a cycle of positive arcs or a vertex with a positive diagonal entry, then $Z$ contains both of $s$ and $t$ or none of them.

The arc $(s,t)$ of $\Gamma$ lies on a cycle, which is a mixed pair by (i). So $S_{ts}=+$. By (ii) every negative arc of $\Gamma$ can be replaced by a
path of positive arcs. So $D$ is strongly connected. Let $(t,w)$ be an arc of $D$ with $w\ne s$, and let $P$ be a path of $D$ from $w$ to $s$. By (ii)
$P$ passes through $t$, since otherwise $t,w,\dots,s$ would be a second path from $t$ to $s$. The part of $P$ from $w$ to $t$ and the arc $(t,w)$ form
a cycle that contains $t$ but not $s$, against (iii). For the arcs that enter $s$ we use the transposed pattern. This proves (a). The statement (b) is
contained in (iii) and (ii).
\end{proof}

A \emph{nonsingular $M$-matrix} is a matrix $N=\kappa I-P$ with $P\ge0$ such that $\kappa$ is larger than the spectral radius of $P$. We use the
following facts \cite[Chapter 6]{BP}. The diagonal entries of $N$ are positive, $N^{-1}\ge0$, all eigenvalues of $N$ have positive real part, and
principal submatrices of $N$ and their Schur complements in $N$ are nonsingular $M$-matrices. Conversely, a matrix whose entries outside the diagonal
are not positive is a nonsingular $M$-matrix if it has a principal submatrix such that this submatrix and its Schur complement are nonsingular
$M$-matrices. Since $e^{-\sigma N}=e^{-\sigma\kappa}e^{\sigma P}\ge0$ for $\sigma\ge0$, we have for real $\eta$
\begin{equation}\label{eq:laplace}
  (N+i\eta I)^{-1}=\int_0^\infty e^{-i\eta\sigma}e^{-\sigma N}\,d\sigma,\qquad\text{hence}\qquad \bigl|(N+i\eta I)^{-1}\bigr|\le N^{-1}
\end{equation}
entry by entry.

\section{\texorpdfstring{$M$}{M}-matrices and descents}\label{sec:descents}

Let $Y$ be a finite digraph without loops, and let $\MM(Y)$ be the set of all nonsingular $M$-matrices $N=(n_{jk})$, indexed by the vertices of $Y$,
such that for $j\ne k$ we have $n_{jk}<0$ if $(j,k)$ is an arc of $Y$, and $n_{jk}=0$ otherwise. Let $w$ be a vertex of $Y$. A \emph{descent from $w$}
is a sequence $P_1,\dots,P_m$, $m\ge1$, of pairwise disjoint paths of $Y-w$ such that there are an arc from $w$ to the first vertex of $P_1$ and an
arc from the last vertex of $P_1$ to $w$, and such that (2) in the introduction holds with $Y$ in place of $D$. We call $Y$ \emph{tame at $w$} if in
every descent from $w$ all paths have at most two vertices.

A pair $(a,b)$ of vertices of $Y-w$ is a \emph{$w$-pair} if $(w,a)$ and $(b,w)$ are arcs and $Y-w$ has a path from $a$ to $b$. Here $a=b$ is allowed.
If $(a,b)$ is an arc of a digraph $H$, let $H/ab$ be the digraph in which $a$ and $b$ are contracted to one vertex $ab$, where arcs between $a$ and
$b$ and multiple arcs are dropped. Then the following holds.
\begin{equation}\label{eq:rec}
\begin{aligned}
  &\text{$Y$ is tame at $w$ if and only if for every $w$-pair $(a,b)$ one of the following holds:}\\
  &\text{$a=b$, and $Y-w$ is tame at $a$;}\\
  &\text{$a\ne b$, the arc $(a,b)$ is the only path from $a$ to $b$ in $Y-w$, and $(Y-w)/ab$ is tame at $ab$.}
\end{aligned}
\end{equation}
Indeed, the possible first paths $P_1$ are the paths of $Y-w$ from $a$ to $b$ for the $w$-pairs $(a,b)$. If they all have at most two vertices, then
for $a\ne b$ the arc $(a,b)$ is the only one, and the sequences $P_2,\dots,P_m$ that continue $P_1$ are the descents of $Y-w$ from $a$, or those of
$(Y-w)/ab$ from $ab$.

\begin{lemma}\label{lem:tame}
The following statements are equivalent.
\begin{enumerate}
\item[(i)] $Y$ is tame at $w$.
\item[(ii)] $\im\bigl((N+iI)^{-1}\bigr)_{ab}\le0$ for all $N\in\MM(Y-w)$ and all $w$-pairs $(a,b)$.
\item[(iii)] $\im d(N)\ge0$ for all $N\in\MM(Y)$, where $d(N)=1/\bigl((N+iI)^{-1}\bigr)_{ww}$.
\end{enumerate}
If they hold, then $\im d(N)\ge1$ in \textup{(iii)}.
\end{lemma}

\begin{proof}
We use induction on the number of vertices of $Y$. If $w$ is the only vertex, all statements hold, with $d(N)=n_{ww}+i$. Let $Y$ have more vertices.
For $N\in\MM(Y)$ let $N'$ be the matrix without the row and the column $w$. Then
\begin{equation}\label{eq:d}
  d(N)=n_{ww}+i-\sum_{a,b\ne w}n_{wa}\bigl((N'+iI)^{-1}\bigr)_{ab}n_{bw}.
\end{equation}
Here $n_{wa}n_{bw}\ge0$, and only $w$-pairs $(a,b)$ contribute, because the entry $(a,b)$ of $(N'+iI)^{-1}$ is $0$ if there is no path from $a$ to $b$
in $Y-w$. By \eqref{eq:laplace} and since the Schur complement of $N'$ in $N$ is positive,
\begin{equation}\label{eq:repos}
  \re d(N)\ge n_{ww}-\sum_{a,b\ne w}n_{wa}(N'^{-1})_{ab}n_{bw}>0.
\end{equation}

(ii) implies (iii), with $\im d(N)\ge1$, by \eqref{eq:d}. (iii) implies (ii): suppose that $\im((N'+iI)^{-1})_{ab}=\delta>0$ for some $N'\in\MM(Y-w)$
and a $w$-pair $(a,b)$. For $\lambda>0$ let $N$ have the block $N'$, the entries $n_{wa}=n_{bw}=-\lambda$, the entry $-1$ at the other arcs that begin
or end in $w$, and $n_{ww}=1+\sum n_{wj}(N'^{-1})_{jk}n_{kw}$. The Schur complement of $N'$ in $N$ is $1$, so $N\in\MM(Y)$. By \eqref{eq:d} $\im
d(N)=1-\delta\lambda^2+O(\lambda)$ for $\lambda\to\infty$, and this is negative for large $\lambda$, against (iii).

(i) implies (ii): let $(a,b)$ be a $w$-pair and $N'\in\MM(Y-w)$. If $a=b$, then $Y-w$ is tame at $a$ by \eqref{eq:rec}. By the induction hypothesis
(iii) holds for $Y-w$ and $a$ with $\im\ge1$, so $\im((N'+iI)^{-1})_{aa}<0$. Let $a\ne b$. Let $R$ be the set of the vertices of $Y-w$ other than $a$
and $b$, let $N''$ be the block of $N'$ with the index set $R$, and $K=(N''+iI)^{-1}$. The Schur complement of $N''+iI$ in $N'+iI$ has the entries
\begin{equation}\label{eq:schur}
\begin{aligned}
  \sigma_{aa}&=n_{aa}+i-\sum n_{aj}K_{jk}n_{ka},&\quad\sigma_{ab}&=n_{ab}-\sum n_{aj}K_{jk}n_{kb},\\
  \sigma_{bb}&=n_{bb}+i-\sum n_{bj}K_{jk}n_{kb},&\quad\sigma_{ba}&=n_{ba}-\sum n_{bj}K_{jk}n_{ka},
\end{aligned}
\end{equation}
where $j$ and $k$ run through $R$. By \eqref{eq:rec} the arc $(a,b)$ is the only path from $a$ to $b$ in $Y-w$. So the sum in $\sigma_{ab}$ is $0$,
$\sigma_{ab}=n_{ab}<0$, and
\begin{equation}\label{eq:F}
  \bigl((N'+iI)^{-1}\bigr)_{ab}=\frac{-\sigma_{ab}}{\sigma_{aa}\sigma_{bb}-\sigma_{ab}\sigma_{ba}}=\frac{|n_{ab}|}F,\qquad F=\sigma_{aa}\sigma_{bb}+|n_{ab}|\sigma_{ba}.
\end{equation}
By \eqref{eq:rec} the digraph $Y^*=(Y-w)/ab$ is tame at $ab$. Its restriction to the vertices other than $ab$ is the restriction of $Y$ to $R$. By the
induction hypothesis (ii) holds for $Y^*$ and $ab$: $\im K_{jk}\le0$ if there are an arc from $a$ or $b$ to $j$, an arc from $k$ to $a$ or $b$, and a
path from $j$ to $k$ in $R$. Without such a path $K_{jk}=0$. So $\im\sigma_{aa}\ge1$, $\im\sigma_{bb}\ge1$ and $\im\sigma_{ba}\ge0$. As in
\eqref{eq:repos}, $\re\sigma_{aa}>0$ and $\re\sigma_{bb}>0$. Therefore $\im F\ge\re\sigma_{aa}\im\sigma_{bb}+\im\sigma_{aa}\re\sigma_{bb}>0$, and
$\im(|n_{ab}|/F)<0$.

(ii) implies (i): we verify the condition in \eqref{eq:rec} for a $w$-pair $(a,b)$. If $a=b$, then (ii) says that (iii) holds for $Y-w$ and $a$. By
the induction hypothesis $Y-w$ is tame at $a$. Let $a\ne b$. We first show that $(a,b)$ is the only path from $a$ to $b$ in $Y-w$. Suppose that there
is one with $k\ge3$ vertices. Let $\varphi=5\pi/(4k)$, so $0<\varphi<\pi/2$. For $\varepsilon\ge0$ let $N_\varepsilon$ have the diagonal entries
$\cot\varphi$, the entries $-1$ at the arcs of the path, $-\varepsilon$ at the other arcs of $Y-w$, and zeros elsewhere. The matrix $N_0$ is
triangular for a suitable order of the vertices, so it is a nonsingular $M$-matrix, and $N_\varepsilon\in\MM(Y-w)$ for small $\varepsilon>0$. The
entry $(a,b)$ of $(N_0+iI)^{-1}$ is $(\cot\varphi+i)^{-k}$. It has the argument $-5\pi/4$ and so a positive imaginary part. For small $\varepsilon>0$
the same is true for $N_\varepsilon$, against (ii).

It remains to show that $(Y-w)/ab$ is tame at $ab$. Otherwise, by the induction hypothesis, (ii) fails for this digraph. So with $R$ as above there
are a matrix $N''\in\MM(Y|_R)$, where $Y|_R$ is the restriction of $Y$ to $R$, and $j,k\in R$ such that there are an arc from $a$ or $b$ to $j$ and an
arc from $k$ to $a$ or $b$, and $\im K_{jk}>0$ for $K=(N''+iI)^{-1}$. In particular there is a path from $j$ to $k$ in $R$. The arcs $(a,j)$ and
$(k,b)$ do not both exist, since $(a,b)$ is the only path from $a$ to $b$. So one of the three cases below holds. Let $\gamma=(N''^{-1})_{jk}$. Then
$\gamma\ge|K_{jk}|>0$ by \eqref{eq:laplace}. In each case we define a matrix $N_0$ with the block $N''$, with $n_{ab}=-1$, two more nonzero entries
$-\lambda$ and the diagonal entries $n_{aa},n_{bb}$. We show that $N_0$ is a nonsingular $M$-matrix, by looking at the Schur complement of $N''$, and
that $\im F<0$ in \eqref{eq:F}. If we replace the zeros of $N_0$ at the other arcs of $Y-w$ by small negative numbers, we get a matrix in $\MM(Y-w)$,
and by \eqref{eq:F} and continuity it contradicts (ii).

\emph{Case 1: $(a,j)$ and $(k,a)$ are arcs.} Let $n_{aj}=n_{ka}=-\lambda$ and $n_{aa}=1+\lambda^2\gamma$. The Schur complement has the rows $(1,-1)$
and $(0,n_{bb})$. We have $\sigma_{ba}=0$, $\sigma_{bb}=n_{bb}+i$ and $\im\sigma_{aa}=1-\lambda^2\im K_{jk}$. We choose $\lambda$ so large that this
is negative, and then $n_{bb}$ so large that $\im F=\re\sigma_{aa}+n_{bb}\im\sigma_{aa}<0$.

\emph{Case 2: $(b,j)$ and $(k,b)$ are arcs.} This is Case 1 with $a$ and $b$ exchanged: $n_{bj}=n_{kb}=-\lambda$, $n_{bb}=1+\lambda^2\gamma$, and
$n_{aa}$ is large. The Schur complement has the rows $(n_{aa},-1)$ and $(0,1)$.

\emph{Case 3: $(b,j)$ and $(k,a)$ are arcs.} Let $n_{aa}=n_{bb}=\nu$ and $n_{bj}=n_{ka}=-\lambda$ with $\lambda^2=\nu^2/(2\gamma)$. The Schur
complement has the rows $(\nu,-1)$ and $(-\lambda^2\gamma,\nu)$. Its determinant is $\nu^2/2$, and it is a nonsingular $M$-matrix. Here
$F=(\nu+i)^2-\lambda^2K_{jk}$, and $\im F=2\nu-\nu^2\im K_{jk}/(2\gamma)$ is negative for large $\nu$.
\end{proof}

\section{Separated mixed pairs}\label{sec:separated}

We prove Theorem \ref{thm:main} together with a statement for several negative entries. Let $S$ have order at least $2$ and at least one negative
entry outside the diagonal. We assume that $D$ satisfies Lemma \ref{lem:abc}(a) for every negative entry $S_{st}$ outside the diagonal, that $S_{ss}$
and $S_{tt}$ are never positive for these entries, and that no two of them have a common index. By Lemma \ref{lem:abc} the first two assumptions are
necessary. We contract every arc $(t,s)$ of $D$ with $S_{st}=-$ to one vertex, which we call a \emph{pair node}. The other vertices are called
\emph{single}. Let $D'$ be this digraph, and let $H$ be its restriction to the pair nodes and the bound single vertices. A \emph{cluster} is a strong
component of $H$ that contains a pair node. We assume that every cluster contains exactly one pair node. Let $D''$ be the digraph that arises from
$D'$ if every cluster is contracted to one vertex. Loops and multiple arcs are dropped in $D'$ and $D''$.

\begin{theorem}\label{thm:separated}
Under these assumptions $S$ requires EEP if and only if the following conditions hold.
\begin{enumerate}
\item[(C$'$)] Some single vertex is free.
\item[(D$'$)] Every cluster is tame at its pair node.
\item[(E$'$)] Every cycle of $D''$ contains at least as many free vertices as clusters.
\end{enumerate}
If one of them fails, then $S$ does not even require EEN.
\end{theorem}

A cycle of $D''$ that contains a cluster contains a free vertex, since otherwise it would lie in $H$ and hence in the cluster. So (E$'$) says nothing
new if there is only one negative entry. Before the proof we give two examples and deduce Theorem \ref{thm:main}.

(1) Let $D$ be a cycle of length $n$, let the diagonal of $S$ be $0$, and let the negative entries of $S$ be at the places $(k,j)$ for $m\ge1$
pairwise disjoint arcs $(j,k)$ of $D$. Then $D''=D'$ is a cycle with $m$ clusters and $n-2m$ free vertices, and $S$ requires EEP if and only if
$n\ge3m$.

(2) Let $D$ have the vertices $a_1,t_1,s_1,a_2,t_2,s_2,v$ and the arcs of the cycles $a_1,t_1,s_1$ and $a_2,t_2,s_2$ and $a_1,v,a_2$. Let
$S_{s_1t_1}=S_{s_2t_2}=-$, let $a_1$ and $a_2$ be bound, and let the other diagonal entries be $0$. Then $D''$ is a cycle with two clusters and one
free vertex. So $S$ does not require EEP. Tests with random matrices do not show this: $300$ of them were all EEP. The file \file{matrices.json}
(Section \ref{sec:programs}) contains a matrix with this pattern that is not EEP.

\begin{proof}[Proof of Theorem \ref{thm:main}]
Let $S$ be irreducible with exactly one negative entry $S_{st}$ outside the diagonal. If $S$ requires EEN, then (A), (B) and (C) hold by Lemma
\ref{lem:abc}. If (A) and (B) hold, then the assumptions above are satisfied, (C$'$) is the same as (C), and (E$'$) holds. The vertices of a descent
lie in the cluster of the pair node, and so (D$'$) is the same as (D). So by Theorem \ref{thm:separated} each of the properties EEP and EEN is
required if and only if (A) to (D) hold. A pattern that is not irreducible does not require EEP and violates (A).
\end{proof}

\subsection{Preparation}\label{sec:prep}

Let $A\in\QQ(S)$. For a pair node $w$ that comes from the arc $(t,s)$ let $b_w=a_{ts}$, $c_w=-a_{st}$, $p_w=-a_{ss}$, $q_w=-a_{tt}$ and
$F_w(z)=(z+p_w)(z+q_w)+b_wc_w$. For a single vertex $j$ let $F_j(z)=z-a_{jj}$. For nodes $N\ne N'$ of $D'$ let $f(N,N')$ be the entry of $A$ at the
arc of $D$ from $N$ to $N'$, multiplied by $b_N$ if $N$ is a pair node, and $0$ if there is no such arc. An arc of $D$ between different nodes that
begins at a pair node begins at its vertex $s$, and one that ends at a pair node ends at its vertex $t$. Let $\ell$ be the maximum of $0$ and the
diagonal entries of $A$. Let $\re z>\ell$ and $Ax=zx$ with $x\ne0$. We put $W_j=x_j$ for single vertices and $W_w=x_t$ for pair nodes. The row $t$ of
$A$ gives $b_wx_s=(z+q_w)x_t$. With this the other rows give
\begin{equation}\label{eq:nodes}
  F_N(z)W_N=\sum_{N'}f(N,N')W_{N'}\qquad\text{for all nodes $N$.}
\end{equation}
So $W\ne0$, and conversely every solution $W\ne0$ of \eqref{eq:nodes} gives an eigenvector. We have $F_N(z)\ne0$ for all $N$, because the zeros of
$F_w$ have real part at most $0$.

For real $\xi>\ell$ let $R(\xi)$ be the matrix with the entries $f(N,N')/F_N(\xi)$. It is nonnegative and irreducible, and its positive entries are
strictly decreasing and tend to $0$ for $\xi\to\infty$. So its spectral radius $\varrho(\xi)$ is continuous and strictly decreasing with the limit
$0$. Suppose that (C$'$) holds. Then $F_j(\ell)=0$ for some single vertex $j$. This vertex lies on a cycle of $D'$, of length $k$ say, and
$\varrho(\xi)^k$ is at least the product of the entries of $R(\xi)$ along this cycle. So $\varrho(\xi)\to\infty$ as $\xi$ decreases to $\ell$, and
there is exactly one $h>\ell$ with $\varrho(h)=1$. By the theorem of Perron and Frobenius \eqref{eq:nodes} has a positive solution for $z=h$, unique
up to a factor. So $h$ is an eigenvalue of $A$ with a positive right eigenvector $x$ and an eigenspace of dimension $1$. In the same way $A^T$ has a
positive eigenvector $y$ for an eigenvalue $h'>\ell$. We have $h'=h$, because $h'y^Tx=y^TAx=hy^Tx$, and since $y^Tx>0$, $h$ is a simple eigenvalue.
There is no real eigenvalue $z>h$, because then \eqref{eq:nodes} would give $|W|\le R(z)|W|$ and $\varrho(z)\ge1$. This section does not use that
every cluster contains only one pair node.

\subsection{The conditions are sufficient}\label{sec:sufficient}

Let the conditions hold and $A\in\QQ(S)$. Let $P>0$ be a vector with $R(h)P=P$. Suppose that $z=\xi+i\eta\ne h$ is an eigenvalue with $\xi\ge h$. It
is not real, and we may assume $\eta>0$. Let $W\ne0$ be as in \eqref{eq:nodes} and $V_N=|W_N|/P_N$. Since $R(\xi)\le R(h)$, we have $R(\xi)P\le P$.
For a single vertex $j$ outside of the clusters \eqref{eq:nodes} gives $|W_j|\le\varrho_j\sum R(\xi)_{jN'}P_{N'}V_{N'}$ with
$\varrho_j=(\xi-a_{jj})/|z-a_{jj}|$, and so
\begin{equation}\label{eq:single}
  V_j\le\varrho_j\max\{V_{N'}:f(j,N')>0\},\qquad\varrho_j<1,\qquad\varrho_j\le\xi/|z|\text{ if $j$ is free}.
\end{equation}
The last inequality holds because $a_{jj}\ge0$ and $\kappa/\sqrt{\kappa^2+\eta^2}$ increases with $\kappa>0$.

Now let $C$ be a cluster with the pair node $w$ from the arc $(t,s)$ and the set $B$ of bound vertices. We omit the index $w$ of $b_w$, $F_w$ and so
on. Let $M$ be the block of $A$ on $B$, let $u_j=a_{sj}$ and $v_j=a_{jt}$ for $j\in B$, and let
\begin{equation}\label{eq:K}
  g(z)=u^T(zI-M)^{-1}v,\qquad X(z)=F(z)-b\,g(z),\qquad K(z)=\begin{pmatrix}F(z)&-bu^T\\-v&zI-M\end{pmatrix}.
\end{equation}
Since there is a free vertex outside of $C$, the block of $R(\xi)$ on $C$ is a proper principal submatrix of an irreducible matrix with spectral
radius at most $1$. So its spectral radius is less than $1$. This means that $K(\xi)$ is a nonsingular $M$-matrix. Hence $\xi I-M$ is one, too, and
$X(\xi)>0$. We claim that, with $\mu=1-i\eta/(2\xi)$,
\begin{equation}\label{eq:claim}
  |K(z)^{-1}|\le|\mu|\,K(\xi)^{-1}\qquad\text{entry by entry.}
\end{equation}
By \eqref{eq:laplace} $|(zI-M)^{-1}|\le(\xi I-M)^{-1}$, so $|g(z)|\le g(\xi)$. The matrix $N=(\xi I-M)/\eta$ belongs to $\MM(C-w)$, and
$(zI-M)^{-1}=\eta^{-1}(N+iI)^{-1}$. The products $u_av_b$ that are not $0$ belong to arcs $(w,a)$ and $(b,w)$ of $C$. So (D$'$) and Lemma
\ref{lem:tame} give $\im g(z)\le0$. Therefore $\re(\mu g(z))=\re g(z)+\frac\eta{2\xi}\im g(z)\le g(\xi)$. From $F(z)=F(\xi)-\eta^2+i\eta(2\xi+p+q)$ we
get $\re(\mu F(z))=F(\xi)+\eta^2(p+q)/(2\xi)\ge F(\xi)$. Hence $\re(\mu X(z))\ge X(\xi)>0$ and $|X(z)|\ge X(\xi)/|\mu|$. With $G=(zI-M)^{-1}$ we have
\begin{equation}\label{eq:inverse}
  K(z)^{-1}=\begin{pmatrix}1/X(z)&b\,u^TG/X(z)\\ Gv/X(z)&G+b\,Gvu^TG/X(z)\end{pmatrix}.
\end{equation}
Since $|\mu|\ge1$, the modulus of each entry is at most $|\mu|$ times the same entry for $\xi$. This is \eqref{eq:claim}. Let $V'$ be the maximum of
$V_{N'}$ over the $N'$ outside of $C$ with $f(N,N')>0$ for some $N$ in $C$, and let $y_N=\sum_{N'\notin C}f(N,N')P_{N'}$ for $N$ in $C$. By
\eqref{eq:nodes} and \eqref{eq:claim} the part $W_C$ of $W$ satisfies $|W_C|\le|\mu|V'K(\xi)^{-1}y$. The inequality $R(\xi)P\le P$ says that
$K(\xi)P_C\ge y$, so $P_C\ge K(\xi)^{-1}y$. Therefore $V_N\le|\mu|V'$ for all $N$ in $C$.

For a cluster $C$ let $V_C=\max\{V_N:N\in C\}$ and $\varrho_C=|\mu|$. Then $V_N\le\varrho_N\max V_{N'}$ for every vertex $N$ of $D''$, where the
maximum is over the arcs $(N,N')$ of $D''$. We start at a vertex with $V_N>0$ and go on along an arc to a vertex where this maximum is attained, until
a vertex is repeated. This gives a cycle of $D''$ for which the product of the numbers $\varrho_N$ is at least $1$. Let $k$ be the number of its
clusters. By \eqref{eq:single} the product is less than $1$ if $k=0$. If $k\ge1$, then by (E$'$) it is at most $(|\mu|\xi/|z|)^k$, and
$|\mu|\xi/|z|=\sqrt{\xi^2+\eta^2/4}/\sqrt{\xi^2+\eta^2}<1$. In both cases we have a contradiction. So all eigenvalues other than $h$ have real part
less than $h$, and $A$ is EEP by Lemma \ref{lem:pf}(a).

\subsection{The conditions are necessary}\label{sec:necessary}

If one of the conditions fails, we construct a matrix $A_0$ as in Lemma \ref{lem:fit}. If (C$'$) fails, let $A_0$ have the entries $a_{ts}=1$ and
$a_{st}=-1$ for all mixed pairs, $-1$ on the diagonal at the single vertices, and zeros elsewhere. Its eigenvalues are $\pm i$ and $-1$.

Let (D$'$) fail for a cluster $C$. We use the notation of \eqref{eq:K}. By Lemma \ref{lem:tame} there are $N\in\MM(C-w)$ and $a,a'\in B$ such that
$(s,a)$ and $(a',t)$ are arcs of $D$ and $\delta=\im G>0$ for $G=((N+iI)^{-1})_{aa'}$. Let $\xi>0$ be smaller than all diagonal entries of $N$, and
let $M=\xi I-N$, $u_a=v_{a'}=1$, and all other entries of $u$ and $v$ be $0$. Then $g(\xi+i)=G$ and $g(\xi)=(N^{-1})_{aa'}$ do not depend on $\xi$.
Let
\[
  b=\frac{2\xi}\delta,\qquad c=\re G+\frac{1-\xi^2}b,\qquad p=q=0.
\]
For small $\xi$ we have $bc=1-\xi^2+b\re G>0$. The matrix with these entries on $C$ fits $S$. Its characteristic polynomial is
$\det(zI-M)(z^2+bc-b\,g(z))$. For $z=\xi+i$ the second factor is $\xi^2-1+bc-b\re G+i(2\xi-b\delta)=0$. So $\xi+i$ is an eigenvalue. All eigenvalues
of $M$ have real part less than $\xi$. The function $\zeta^2+bc-b\,g(\zeta)$ is increasing for real $\zeta\ge\xi$, and at $\zeta=\xi$ it is
$1-b\,(g(\xi)-\re G)$, which is positive for small $\xi$. So there is no real eigenvalue $\zeta\ge\xi$. We fill the matrix up with zeros.

Let (E$'$) fail for a cycle $Z$ of $D''$ with the clusters $C_1,\dots,C_k$, $f<k$ free vertices and $q$ bound vertices. We have seen that $f\ge1$, so
$k\ge2$. For every arc of $Z$ we choose an arc of $D'$ from which it comes. For each $l$ let $w_l$ be the pair node of $C_l$, which comes from the arc
$(t_l,s_l)$, let $B_l$ be the set of the bound vertices of $C_l$, and let $N_l$ and $N_l'$ be the nodes of $C_l$ at which $Z$ enters and leaves $C_l$.
Let $n$ be the order of $S$, $\alpha=1/(2n)$, and let $A_0$ have the following entries: $1$ at $(t_l,s_l)$ and $-c_l<0$ at $(s_l,t_l)$; $-L$ at
$(j,j)$, $\alpha L$ at the arcs $(j,j')$ and $(j,t_l)$, and $\alpha$ at the arcs $(s_l,j)$ for $j,j'\in B_l$; $-\beta_1,\dots,-\beta_q<0$ on the
diagonal at the bound vertices of $Z$; $\kappa>0$ at one of the arcs of $Z$ and $1$ at the others; and zeros elsewhere. Let $K_l$, $X_l$, $M_l$ and
$g_l$ be as in \eqref{eq:K} for $C_l$, and let $T_l(z)$ be the entry $(N_l,N_l')$ of $K_l(z)^{-1}$. By \eqref{eq:nodes}, a number $z$ with $\re z>0$
and $\det K_l(z)\ne0$ for all $l$ is an eigenvalue of $A_0$ if and only if
\begin{equation}\label{eq:once}
  \kappa=\Phi(z),\qquad\Phi(z)=\frac{z^f(z+\beta_1)\cdots(z+\beta_q)}{T_1(z)\cdots T_k(z)}.
\end{equation}

Let $E_l$ be the $0$-$1$ matrix of the arcs inside of $B_l$ and $H_l=(I-\alpha E_l)^{-1}\ge0$. For $L\to\infty$ the matrix
$L(zI-M_l)^{-1}=((1+z/L)I-\alpha E_l)^{-1}$ tends to $H_l$. So $(zI-M_l)^{-1}v$, $L\,u^T(zI-M_l)^{-1}$ and $g_l(z)$ tend to limits that do not depend
on $z$. The first two limits are positive vectors, because in $C_l$ every vertex of $B_l$ is reached from $w_l$ and leads to $w_l$. Let $\gamma_l\ge0$
be the third limit. We choose $c_l=1+\gamma_l+2\delta\theta_l$ with a small $\delta>0$ and a real $\theta_l$. By \eqref{eq:inverse} $T_l(z)$,
multiplied by $L$ if $N_l'\in B_l$, tends to $\alpha_l+\alpha_l'/(z^2+1+2\delta\theta_l)$, where $\alpha_l\ge0$ and $\alpha_l'>0$ depend only on
$C_l$, $N_l$ and $N_l'$. Let $\Phi^0$ be the function in \eqref{eq:once} with these limits in place of the $T_l$. For $z=\delta+i$ we have
$z^2+1+2\delta\theta_l=2\delta(\theta_l+i)+\delta^2$. So for $\delta\to0$
\[
  (2\delta)^{-k}\Phi^0(\delta+i)\to i^f\prod_{j=1}^q(\beta_j+i)\prod_{l=1}^k\frac{\theta_l+i}{\alpha_l'},\qquad
  \delta^{-f}\Phi^0(\delta)\to\prod_{j=1}^q\beta_j\prod_{l=1}^k\frac1{\alpha_l+\alpha_l'},
\]
and $\Phi^0(\delta+i)/\Phi^0(\delta)\to0$, since $k>f$. The arguments of the $\theta_l+i$ can be chosen freely in $(0,\pi)$, those of the $\beta_j+i$
in $(0,\pi/2)$. So the sum of the arguments of the factors of the first limit can take every value in the open interval from $f\pi/2$ to
$f\pi/2+q\pi/2+k\pi$. It contains a multiple of $2\pi$: for $f\le3$ it contains $2\pi$, because $k\ge f+1\ge2$ gives $f\pi/2+k\pi\ge5\pi/2$, and for
$f\ge4$ its length is at least $5\pi$. We choose the $\theta_l$ and $\beta_j$ such that the sum is a multiple of $2\pi$. The argument of $\theta_1+i$
is strictly decreasing in $\theta_1$. So by continuity, for every small $\delta$ and then every large $L$, there is a value of $\theta_1$ near the
chosen one such that $\Phi(\delta+i)$ is real and $0<\Phi(\delta+i)<\Phi(\delta)$. We take these values and $\kappa=\Phi(\delta+i)$. Then $\delta+i$
is an eigenvalue of $A_0$. For real $\zeta\ge\delta$ the matrices $K_l(\zeta)$ are nonsingular $M$-matrices, because $X_l(\zeta)$ increases with
$\zeta$ and $X_l(\delta)$ is close to $1$. The entries of their inverses do not increase with $\zeta$. So $\Phi(\zeta)\ge\Phi(\delta)>\kappa$, and
$\zeta$ is not an eigenvalue of $A_0$. This completes the proof of Theorem \ref{thm:separated}.

\section{Orders four and five}\label{sec:small}

\begin{proposition}\label{prop:tree}
Let $S$ satisfy the assumptions of Section \textup{\ref{sec:separated}}, but let the clusters contain any number of pair nodes. If all cycles of $D'$
have length $2$, then $S$ requires EEP if and only if some single vertex is free.
\end{proposition}

\begin{proof}
The condition is necessary by the first paragraph of Section \ref{sec:necessary}. Let some single vertex be free, let $A\in\QQ(S)$, and let $h$ be as
in Section \ref{sec:prep}. Suppose that $z=\xi+i\eta$ is an eigenvalue with $\xi\ge h$ and $\eta>0$, and let $W\ne0$ be as in \eqref{eq:nodes}. Every
arc of $D'$ lies on a cycle, so its reverse is an arc, too, and the pairs of neighbours form a tree. We choose a root. For a node $N$ with the
children $N_1,\dots,N_k$ let $G_N=F_N(z)-\sum_jf(N,N_j)f(N_j,N)/G_{N_j}$. We have $\im F_N(z)>0$ for all nodes. By induction from the leaves $\im
G_N\ge\im F_N(z)>0$, because $\im(-1/G)>0$ if $\im G>0$. By \eqref{eq:nodes} $G_NW_N=f(N,N')W_{N'}$ for the parent $N'$ of $N$, and $G_NW_N=0$ for the
root $N$. So $W=0$, a contradiction. Hence $A$ is EEP by Lemma \ref{lem:pf}(a).
\end{proof}

\begin{theorem}\label{thm:small}
Let $S$ be a sign pattern of order $4$ or $5$ with at least two negative entries outside the diagonal. Then $S$ requires EEP if and only if it has
exactly two such entries, $D$ satisfies Lemma \textup{\ref{lem:abc}(a)} for both of them, $S_{ss}$ and $S_{tt}$ are not positive if $S_{st}$ is one of
them, and one of the following conditions holds.
\begin{enumerate}
\item[(1)] The order is $5$, the two entries have no common index, the fifth vertex is free, and $D$ has no cycle of length $5$.
\item[(2)] After a permutation of the indices the entries are $S_{21}$ and $S_{32}$, and some vertex other than $1,2,3$ is free or $S_{11}=S_{33}=0$.
\end{enumerate}
\end{theorem}

Together with Theorem \ref{thm:main} this gives all patterns of orders $4$ and $5$ that require EEP and have a negative entry outside the diagonal.
Everything is proved, and only the numbers come from a computation (Section \ref{sec:programs}): for order $4$ there are $6912$ with one such entry
and $864$ of type (2), and for order $5$ there are $3340480$ with one such entry, $5760$ of type (1) and $142560$ of type (2).

\begin{proof}[Proof that the conditions are necessary]
Let $S$ require EEP. Lemma \ref{lem:abc} gives the conditions on $D$, $S_{ss}$ and $S_{tt}$. We call the arcs $(t,s)$ of $D$ with $S_{st}=-$ special.
No other arc leaves $t$ or enters $s$. So the special arcs form disjoint paths, or $D$ is a cycle of special arcs. Suppose that $D$ has a cycle
through all $n$ vertices that contains two special arcs without a common vertex. Let $A_0$ have the entry $1$ at the arcs of this cycle, but $\frac12$
at a third arc if $n=4$. Let it have the entries $-1$, $-1$ if $n=4$ and $-9$, $-10$ if $n=5$ at the negative entries that belong to the two special
arcs, and zeros elsewhere. The characteristic polynomial is $(z^2+1)^2-\frac12$, which has no real zero, or $z(z^2+9)(z^2+10)-1$ as in \cite[Section
1.4]{I}, which has the only real zero $0.01\dots$ and the zeros $0.04\dots\pm3.17\dots i$. This contradicts Lemma \ref{lem:fit}. So there is no such
cycle, and $D$ is not a cycle of special arcs. We contract each path of special arcs to a vertex. A cycle of the contracted digraph gives a cycle of
$D$ that runs through all vertices of the paths that it meets, because the other arcs enter a path only at its first vertex and leave it only at its
last one. If there were three or more special arcs, or two without a common vertex and $n=4$, the contracted digraph would have at most two vertices,
and $D$ would have a cycle as above. So there are two special arcs. If they have no common vertex, then $n=5$, and (1) holds by Proposition
\ref{prop:tree}. Otherwise they are $(1,2)$ and $(2,3)$ after a permutation. If (2) failed, let $A_0$ have the entries $-1$ at $(j,j)$ for $j>3$ and,
in addition, $-1$, $1$, $-1$ at $(1,1)$, $(2,3)$, $(3,2)$ if $S_{11}=-$, or at $(3,3)$, $(1,2)$, $(2,1)$ if $S_{33}=-$, and zeros elsewhere. The
eigenvalues are $-1$ and $\pm i$, against Lemma \ref{lem:fit}.
\end{proof}

\begin{proof}[Proof that the conditions are sufficient]
If (1) holds, then all cycles of $D'$ have length $2$, and Proposition \ref{prop:tree} applies. Let (2) hold and $A\in\QQ(S)$. We contract the
vertices $1,2,3$ to one node $K$ and put $W_K=x_1$ and
\[
  F_K(z)=(z+p_1)(z+p_2)(z+p_3)+c_1(z+p_3)+c_2(z+p_1)
\]
with $p_j=-a_{jj}\ge0$, $c_1=-a_{12}a_{21}>0$ and $c_2=-a_{23}a_{32}>0$. Let $f(K,j)=a_{12}a_{23}a_{3j}$ and $f(j,K)=a_{j1}$ for $j>3$, and
$f(K,K)=\beta=a_{12}a_{23}a_{31}\ge0$. The first two rows of $Ax=zx$ give $a_{12}x_2=(z+p_1)x_1$ and $a_{12}a_{23}x_3=((z+p_1)(z+p_2)+c_1)x_1$. With
this the third row is the equation \eqref{eq:nodes} for $K$. All zeros of $F_K$ have real part at most $0$, because $F_K$ is the characteristic
polynomial of the sum of a real skew-symmetric matrix and the diagonal matrix with the entries $-p_1,-p_2,-p_3$. If no vertex $j>3$ is free, then
$\ell=p_1=p_3=0$ and $F_K(\ell)=0$. So the arguments in Section \ref{sec:prep} remain true: $A$ has a simple real eigenvalue $h>\ell$ with positive
right and left eigenvectors and no larger real eigenvalue. Suppose that $z=\xi+i\eta$ is an eigenvalue with $\xi\ge h$ and $\eta>0$, and let $W\ne0$
and $P$ be as in Section \ref{sec:sufficient}. For a polynomial $q(X)=X^2+2\sigma X+e$ with $\sigma,e\ge0$ we have
\begin{equation}\label{eq:quadratic}
  |z\,q(z)|>\xi\,q(\xi),
\end{equation}
because with $v=q(\xi)-\eta^2$ and $q(z)=v+2i\eta(\xi+\sigma)$ a calculation gives
\[
  |z\,q(z)|^2-\xi^2q(\xi)^2=\eta^2\bigl((v-\xi^2)^2+|z|^2(4(\xi+\sigma)^2-\xi^2)\bigr)>0.
\]

\emph{Case 1: $p_1=p_3=0$.} Then $F_K(X)=X(X^2+p_2X+c_1+c_2)$, and so $|F_N(z)|>F_N(\xi)$ for all nodes $N$. By \eqref{eq:nodes} $|W|\le R(\xi)|W|$,
and equality in one row is possible only if both sides are $0$ there. But $R(\xi)$ is irreducible with spectral radius at most $1$, so
$R(\xi)|W|=|W|>0$. This is a contradiction.

\emph{Case 2: some vertex $j>3$ is free.} Let $M$ be the block of $A$ on the vertices $j>3$. As in Section \ref{sec:sufficient} $\xi I-M$ is a
nonsingular $M$-matrix, so $zI-M$ is invertible, and $W_K\ne0$. We eliminate the vertices $j>3$ from \eqref{eq:nodes} and from $R(\xi)P\le P$ and get
\[
  F_K(z)=\beta+g(z),\qquad F_K(\xi)\ge\beta+g(\xi),\qquad g(z)=a_{12}a_{23}\sum_{j,k>3}a_{3j}\bigl((zI-M)^{-1}\bigr)_{jk}a_{k1}.
\]
Let $M=\Lambda+O$ with the diagonal part $\Lambda$. The series $\sum_l((zI-\Lambda)^{-1}O)^l(zI-\Lambda)^{-1}$ converges to $(zI-M)^{-1}$, because it
converges for $\xi$ and $|z-a_{jj}|\ge\xi-a_{jj}>0$. So $g(z)$ is a sum over walks $j_0,\dots,j_l$ of vertices $j>3$, and the term of a walk is a
nonnegative number divided by $\prod_i(z-a_{j_ij_i})$. There is at most one bound vertex $w>3$, since $n\le5$. So only the walk that consists of $w$
contains no free vertex. Let $\beta'/(z+\omega)$ be its term, where $\beta'\ge0$ and $\omega=-a_{ww}>0$, and let $\beta'=0$, $\omega=1$ if there is no
such $w$. For the sum $g_F$ of all other terms \eqref{eq:single} gives $|g_F(z)|\le(\xi/|z|)g_F(\xi)$. We have $g_F(\xi)>0$, because a path from $3$
to a free vertex $j>3$ and a path from there to $1$ do not meet $1,2,3$ in between. Let
\[
  \Psi(X)=F_K(X)-\beta-\frac{\beta'}{X+\omega}=\frac{U(X)}{X+\omega}.
\]
Then $\Psi(z)=g_F(z)$ and $\Psi(\xi)\ge g_F(\xi)>0$. We claim that $|z\Psi(z)|>\xi\Psi(\xi)$. Then $|g_F(z)|>(\xi/|z|)g_F(\xi)$, a contradiction, and
$A$ is EEP by Lemma \ref{lem:pf}(a).

The polynomial $U$ has degree $4$, $U(\xi)>0$ and $U(-\omega)=-\beta'\le0$. So it has a real zero in $[-\omega,\xi)$. Let $X_0$ be the largest one.
The other zeros of $U$ have real part at most $0$. First, $\Psi'>0$ on $[0,\infty)$, since the coefficients of $F_K$ are nonnegative and that of $X$
is at least $c_1+c_2>0$. So $U$ has at most one zero in $[0,\infty)$, it is simple, and it is $X_0$, since $\Psi(\xi)>0$. Second, suppose that
$U(\zeta)=0$ with $\re\zeta\ge0$ and $\im\zeta>0$. Then $F_K(\zeta)=\beta+\beta'/(\zeta+\omega)$. This is $0$, or it has a positive real part and an
imaginary part $\le0$. But $F_K(X)=(X+a)(X^2+2\sigma X+e)$ with $a,\sigma,e\ge0$. At $\zeta$ the first factor has an argument in $(0,\pi/2]$ and the
second one an imaginary part $2\im\zeta(\re\zeta+\sigma)\ge0$. So $F_K(\zeta)=|F_K(\zeta)|e^{i\varphi}$ with $0<\varphi\le3\pi/2$. Hence
$F_K(\zeta)=0$ and $\beta=\beta'=0$. Then $U=(X+\omega)F_K$, and all its zeros have real part at most $0$. We have shown that $U(X)=(X-X_0)(X+a)q(X)$
with $a\ge0$ and $q$ as in \eqref{eq:quadratic}. Since $-X_0\le\omega$ and $|z+\kappa|/(\xi+\kappa)$ decreases in $\kappa>-\xi$, we have
$|z-X_0|/|z+\omega|\ge(\xi-X_0)/(\xi+\omega)$. With $|z+a|\ge\xi+a$ and \eqref{eq:quadratic} this proves the claim.
\end{proof}

\section{Programs}\label{sec:programs}

The proofs do not use a computation, except for the numbers in the examples. Two Python programs without shared code are ancillary files. The first
one, \file{verify.py}, works in exact arithmetic. It checks the matrices and the numbers of patterns in this paper and tests random matrices for
patterns that satisfy the conditions of the theorems. It also builds matrices that are not EEP, as in the proofs, for random patterns that violate
only (D) and for all patterns of orders $4$ and $5$ that satisfy the conditions on $D$, $S_{ss}$ and $S_{tt}$ in Theorem \ref{thm:small}, but are not
on its lists. The second one, \file{second\_check.py}, counts the patterns with \eqref{eq:rec} in place of descents and computes $e^{\tau A}$ for
$\tau$ up to $2^{40}$ with lower and upper bounds. The file \file{orders45.json} contains the lists of orders $4$ and $5$ up to permutations, and
\file{matrices.json} contains matrices that are not EEP.

\section{Questions}\label{sec:questions}

\begin{question}
Which sign patterns require EEP if a cluster contains more than one pair node, or if negative entries outside the diagonal have a common index? By
Theorem \ref{thm:small} the order is at least $6$ in all open cases.
\end{question}

\begin{question}
Does every irreducible sign pattern of order at least $2$ that requires EEN also require EEP? By Theorem \ref{thm:main} and \textup{\cite[Corollary
1.6]{I}} this is true if there is at most one negative entry outside the diagonal or no mixed pair.
\end{question}

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the
contents.

\end{document}